\documentclass[11pt,letterpaper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\E}{\mathbb{E}}

\newcommand{\cube}{\{-1,1\}^n}
\newcommand{\bcube}{\{0,1\}^n}
\newcommand{\leanid}[1]{{\normalfont\ttfamily\footnotesize\detokenize{#1}}}

\newcommand{\versionline}{}
\newcommand{\abstractstatus}{We give a Lean formalization of the inequality and the equality characterization.}
\newcommand{\auditstatus}{The kernel accepted the theorem and its expanded formulation. Both report precisely \leanid{propext}, \leanid{Classical.choice} and \leanid{Quot.sound}. The source audit covered 1\,544 library modules and found no proof placeholders or uses of \leanid{native_decide}.}

\hypersetup{pdftitle={The arbitrary-mean Tsallis inequality of order 1/2 on the Boolean cube in Lean},
  pdfauthor={Josh Roberts}}
\title{\bfseries The arbitrary-mean Tsallis inequality\\of order $1/2$ on the Boolean cube in Lean}
\author{Josh Roberts\thanks{Independent researcher. The last section describes the use of AI assistance.}}
\date{18 December 2026\versionline}

\begin{document}
\maketitle
\enlargethispage{-0.7\baselineskip}
\begin{abstract}
For a Boolean function observed through a binary symmetric channel,
the order-$1/2$ Tsallis information is at most that of a single
coordinate. At every correlation $\rho$ with $0<|\rho|<1$ the only
extremizers are coordinates and their complements.
\abstractstatus{}
The central step is to propagate a sharp bound from correlation
$5/8$ to smaller correlations. A Bellman induction gives a lower
bound on posterior entropy that depends on the mean. For sufficiently
biased functions this bound leaves room to lower the comparison
curve by a quartic factor. At a hypothetical last contact, an
entropy production estimate then forces the information to grow
faster than the comparison curve, contradicting the direction of
contact. The finite verification separates the dependence on
correlation from the dependence on the posterior value. It uses
71 intervals of the signed mean and 46\,545 rectangles in the mean
and the conditional expectation.
\end{abstract}
What feature of a Boolean function makes its value informative under
noise? A coordinate has two advantages. Its two labels are equally
likely, and all its variation lies in the first Fourier level, which
noise attenuates least among the nonconstant levels
(Section~\ref{sec:signed}). The first advantage concerns the distribution
before observation, the second the distribution after observation.
Neither comparison alone settles the question. A constant, for
instance, has no residual uncertainty at all, but observing the noisy
input tells us nothing about its value.

The distinction matters most when the mean is free to vary. At a
fixed mean, maximizing the information amounts to minimizing the
expected entropy of the posterior. Across means, the initial entropy
changes as well. The theorem says that any reduction in posterior
entropy achieved by a biased function is more than offset by the
loss in initial entropy, provided the correlation is nonzero and
imperfect. In the same range, among balanced functions only a coordinate
and its complement attain equality.

The main issue in the proof is how to use a bound at one correlation
to control smaller correlations. The bound at $5/8$ contains more
information than the extremal inequality itself. It quantifies, as
a function of the mean, how far the posterior entropy lies above a
specified lower threshold. We use part of this margin to strengthen
the proposed inequality at $5/8$. The strengthened comparison has
a smaller derivative, which makes it possible to rule out a first
failure as the correlation decreases.

\section{Statement and scope}

Let $X$ be uniform on $\cube$. Given $X$, independently retain each
sign with probability $(1+\rho)/2$ and reverse it otherwise, obtaining $Y$.
Write $T_\rho g(x)=\E[g(Y)\mid X=x]$. For $g\colon\cube\to\{0,1\}$ put
\[
 b(p)=2\bigl(\sqrt p+\sqrt{1-p}-1\bigr),\qquad
 I(\rho,g)=b(\E g)-\E[b(T_\rho g)].
\]
By exchangeability, $T_\rho g(X)$ is the conditional probability
that $g(Y)=1$ given $X$, and has the same law as the posterior
probability of $g(X)=1$ given $Y$. Thus the first term records the
uncertainty of the label before observation and the second averages
its remaining uncertainty. The function $b$ is the binary specialization
of Tsallis entropy at order $1/2$~\cite{Tsallis1988}. We follow
Javanmard, Mirrokni and Woodruff~\cite[Section~3.4, (28)]{JMW2026}
in measuring information by this decrease in entropy.

\begin{theorem}[Arbitrary-mean inequality]\label{thm:main}
For $n\ge1$, $-1\le\rho\le1$ and every Boolean $g$ as above,
\begin{equation}\label{eq:main_ineq}
 I(\rho,g)\le b(1/2)-b\bigl((1-|\rho|)/2\bigr).
\end{equation}
For $0<|\rho|<1$, equality holds if and only if $g(x)=(1+x_i)/2$
or $g(x)=(1-x_i)/2$ for some $i$.
\end{theorem}

At $\rho=0$ both sides vanish for every $g$. At $|\rho|=1$ the
observation determines the input and all balanced functions attain
equality. In the interior a signed coordinate attains the bound since
its two conditional probabilities are $(1\pm\rho)/2$.

Courtade and Kumar~\cite{CourtadeKumar2014} asked whether a coordinate
maximizes Shannon mutual information in this channel.
Samorodnitsky~\cite[Theorem~1.15]{Samorodnitsky2016} proved the high-noise
case. Proofs for the full range were given by Ky and Tran~\cite{KyTran2026},
Chen et al.~\cite{ChenEtAl2026}, and Mahdavifar and Beirami~\cite{MahdavifarBeirami2026}.
Related extremal problems concern Hellinger distance~\cite[Conjecture~2]{AnantharamEtAl2017},
moments of the noisy posterior~\cite{LiMedard2021} and, more generally,
$\Phi$-stability~\cite{Yu2023}.

For order $1/2$, the distinction between fixed and variable mean is
essential. At balance the first term of $I$ is fixed, so the question
is precisely Yu's symmetric half-order conjecture~\cite[Conjecture~5.16]{YuLocal}.
Javanmard, Mirrokni and Woodruff~\cite[Theorem~1.1]{JMW2026} and
Chen, Watanabe and Yu~\cite[Theorem~1]{ChenWatanabeYu2026} proved this
case. Javanmard, Mirrokni and Woodruff also treated arbitrary means for
$|\rho|\ge9/10$ and asked whether the comparison holds at every
correlation~\cite[Theorem~3.10 and Conjecture~3.11]{JMW2026}.

Le~\cite[Theorem~1]{Le2026} and Ky~\cite[Theorem~1.2]{Ky2026} proved
the arbitrary-mean inequality and characterized equality. Le describes
a numerical verification using \texttt{python-flint} and Arb~\cite[p.~10]{Le2026}
and reports an extension to $[0,1]$-valued functions in a later
manuscript~\cite[abstract]{LeExtended2026}. Ky describes a partial
Lean formalization as of 14 December 2026~\cite[Section~8]{Ky2026}.

Here we give a Lean formalization of Theorem~\ref{thm:main} in all positive
dimensions. We combine downward continuation as in Le with Ky's
entropy production and first-level estimates. The key quantitative
question is how much the inductive estimate at $5/8$ allows us to
lower the comparison curve. We determine this allowance on intervals
of the mean and certify the resulting slope inequalities using finite
chains of chords. Section~\ref{sec:verification} describes the kernel
checks and a second formulation of the theorem in finite sums; the
standalone Lean archive is available at
\url{https://github.com/jrobert1430-cyber/conj39-lean}.

\subsection{Signed normalization}\label{sec:signed}

Write $r=|\rho|$. Reflecting all input coordinates changes the sign
of the correlation in the noise operator and preserves uniform
averages. We use the reflection and signed coordinates
of~\cite[Lemma~4.1 and Proposition~4.2]{JMW2026}, retaining the
mean term as in~\cite[(E.8)]{Ky2026}. Put
\[
 f=2g-1,\quad m=\E f,\quad Z=T_r f,\qquad
 D(t)=\sqrt{\frac{1+t}{2}}+\sqrt{\frac{1-t}{2}}
     =\sqrt{1+\sqrt{1-t^2}}.
\]
This change of variables puts the two labels on equal footing.
Exchanging them sends $m$ to $-m$ and $Z$ to $-Z$, leaving the
even function $D$ unchanged. To compare $f$ with a coordinate, define
\[
 d(r)=\frac{D(m)-\E D(Z)}{\sqrt2},\qquad
 \delta(r)=1-\frac{D(r)}{\sqrt2},\qquad
 G_r(f)=\sqrt2\bigl(\delta(r)-d(r)\bigr).
\]
In these units $d$ is the information of $f$, $\delta$ that of a
coordinate, and $G_r$ is proportional to the advantage of the
coordinate. Indeed $I(\rho,g)=2\sqrt2\,d(r)$. For $0<r<1$ it suffices to
prove $G_r(f)>0$ whenever $f$ is not a signed coordinate. We write
$\widehat f(S)=\E[f(X)\prod_{i\in S}X_i]$ and
$W_1(f)=\sum_i\widehat f(\{i\})^2$, following standard Fourier notation on
the Boolean cube~\cite[Chapters~1--2]{ODonnell2014}. The noise operator multiplies
coefficient $S$ by $r^{|S|}$, so $W_1(Z)=r^2 W_1(f)$.

\subsection{How the proof fits together}

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Range of $r$ & Main estimate\\
\midrule
$[0,25/256]$ & Fourier moments and control of the lower tail\\
$[25/256,5/8]$ & Last contact with a weighted comparison curve\\
$[5/8,33/50]$ & Bellman induction on ordered coordinate restrictions\\
$[33/50,9/10]$ & Eight local profile comparisons\\
$[9/10,1]$ & A Gaussian profile and the balanced inequality\\
\bottomrule
\end{tabular}
\end{center}

The third interval plays two roles. It gives strictness away from
signed coordinates at $r_*=5/8$, and it supplies a lower bound for
$\E D(T_{r_*}f)$ as a function of $m$. For $m>1/2$ we use the size
of this lower bound to strengthen the comparison on the second
interval. Strictness alone would discard that information.
The neighboring intervals share their endpoints. Thus the last-contact
argument only has to treat $25/256<r<5/8$.

\section{Induction and the outer correlation ranges}
\label{sec:induction}

\subsection{The Bellman bound at and above \texorpdfstring{$5/8$}{5/8}}

A useful feature of the profile induction
in~\cite[Proposition~4.16]{JMW2026} is that a scalar inequality can
control both restrictions of a function in every dimension.
For a related criterion see Chen, Watanabe and
Yu~\cite[Proposition~1]{ChenWatanabeYu2026}. Here we keep separate
bounds for each restriction and its complement.

For a monotone indicator $g$ of mean $c$, seek a lower bound
$U(c)\le\E\sqrt{T_r g}$. The two restrictions of $g$ at a coordinate
are ordered. Write $u,v$ for their noisy conditional probabilities,
and $c_0,c_1$ for their means. Thus $0\le u\le v\le1$ and
$c=(c_0+c_1)/2$. Averaging over the split coordinate gives
$\E\sqrt{T_r g}=\E K_r(u,v)$, where
\begin{equation}\label{eq:bellman_kernel}
 K_r(u,v)=\frac12\left(\sqrt{\frac{1+r}2u+\frac{1-r}2v}
                 +\sqrt{\frac{1-r}2u+\frac{1+r}2v}\right).
\end{equation}
For each restriction $h$, its reflected complement $1-h(-x)$ is
also monotone. The inductive hypothesis thus controls the expectations
of $\sqrt u,\sqrt{1-u},\sqrt v,\sqrt{1-v}$ from below.

The obstacle is that $u$ and $v$ depend on the same remaining
coordinates. Their separate means give little control over their
joint law. We therefore seek a pointwise lower bound whose expectation
uses only quantities already controlled by induction. Subtracting
the linear part of the square root isolates just such a quantity.
Put $R(x)=\sqrt x-x$. Our certificate, \leanid{BellmanDualCert}
in \leanid{Conj39MidRhoBase}, is a
pointwise minorant on the whole ordered triangle,
\begin{align*}
 K_r(u,v)\ \ge\ a+a_0u+a_1v
   &+e_0R(u)+e'_0R(1-u)\\
   &+e_1R(v)+e'_1R(1-v),
\end{align*}
with the four $e$ coefficients nonnegative. Its expectation is at least
\[
 a+\sum_{i=0}^1\left(a_i c_i+e_i(U(c_i)-c_i)
              +e'_i(U(1-c_i)-(1-c_i))\right).
\]
Comparing this quantity with $U(c)$ proves the induction step. The
base cases require $U(0)\le0$ and $U(1)\le1$. The
normalization $U(1/2)=D(r)/2$ is forced if the coordinate case is
to be sharp.

For a nonconstant indicator with $c\ne1/2$, the additional
one-variable comparison is
\begin{equation}\label{eq:offbalance}
 U(c)+U(1-c)>\sqrt c+\sqrt{1-c}-\sqrt2+D(r).
\end{equation}
Adding the two induction bounds therefore proves strictness.
When $c=1/2$, choose an active coordinate. Monotonicity implies
$c_0<c_1$ and balance implies $c_1=1-c_0$. If $c_0=0$, the two
restrictions are opposite constants and the coordinate determines
$g$. Otherwise $0<c_0<1/2$, and it is exactly on this line that the
dual objective must strictly exceed $U(1/2)$. A pair of identical
restrictions can always be removed by decreasing the dimension.
The compression argument of Corollary~\ref{cor:central} transfers
the equality conclusion to the original function.

\paragraph{The power bound at small means.}
Even when $g$ is balanced, its restrictions can have arbitrarily
small means. Write $U_0$ for the initial profile, $a=1/16$ for the
joining point, and consider
\[
 P_0(c)=U_0(a)(c/a)^q,\qquad
 U(c)=\begin{cases}
 P_0(c)&0\le c<a,\\
 U_0(c)&a\le c\le1.
 \end{cases}
\]
Here $U_0(a)>0$ and $q\ge 1/(2-r^2)$. At $r=5/8$, for example,
$q=40861/65536$ (the first set of parameters in
\leanid{Conj39MidRhoBand_b17c_5_8_Base}). The comparisons are $U_0\le P_0$ on $[0,a]$
and $P_0\le U_0$ on $[a,2a]$. Thus $U\ge U_0$ throughout and
$U\ge P_0$ on $[0,2a]$.

If the parent mean is at most $a$, both child means lie in
$[0,2a]$. Put $p=1-r^2/2$. Borell's reverse
hypercontractivity~\cite{Borell1982} with input exponent $p$ and
output exponent $1/2$ gives the two-point inequality used in
Theorem~\ref{thm:extreme} below, in the form
of~\cite[Theorem~3.2]{MosselEtAl2006}. Combining it with the
triangle inequality for the $\ell^{2p}$ norm gives
\[
 \E K_r(u,v)\ge
 \left(\frac{P_0(c_0)^{2p}+P_0(c_1)^{2p}}{2}\right)^{1/(2p)}
 \ge P_0(c).
\]
The second inequality holds because $2pq\ge1$. For a parent above
$a$ the original dual remains valid, since the four nonnegative
multipliers preserve the increase from $U_0$ to $U$ in each
child bound. The same domination preserves~\eqref{eq:offbalance}
whenever it has been proved for $U_0$.

The implementation divides $[5/8,33/50]$ at $507/800$, $257/400$
and $521/800$ and distributes the numerical checks over 605 modules.
The first 147 suffice for the quantitative bound at $5/8$ in
Section~\ref{app:weighted}. In that bound we can use $U_0$
itself, a fact recorded in \leanid{Conj39WeightedAnchor.raw_profile}.

\subsection{Small correlation}\label{subsec:regime1}

At small correlation the noisy posterior concentrates near its
mean. A local expansion there suggests that its variance should
control the information. Two issues require additional estimates.
The square root has singular derivatives at zero, and for a function
close to a coordinate even a small error in the expansion may exceed
the gap we seek to prove.

Write $s_1=b/2$ and take $c=\E g\le1/2$ by exchange of labels.
For $t=2\min(c,1-c)$ define
\[
 \psi_{\mathrm{alg}}(c)=\tfrac12\min\left\{
 \tfrac75 t^{3/4}-\tfrac25 t^2,\ 
 \tfrac{37}{20}t^{7/8}-\tfrac{18}{25}t^{3/2}-\tfrac{13}{100}t^2\right\}.
\]
The problem of bounding the first Fourier level in terms of the
density is classical~\cite{Chang2002}. Here we need an explicit
bound that remains sharp at balance. A two-point induction in the
spirit of Bobkov~\cite[Lemma~1]{Bobkov1997} gives
$W_1(g)\le\psi_{\mathrm{alg}}(c)^2$ in
\leanid{SmallRhoV2HC.W1_le_psiAlg_sq}. Le~\cite[Lemma~3]{Le2026}
uses a different envelope for the same quantity. Parseval now gives
\begin{equation}\label{eq:var}
 \mathrm{Var}(T_r g)\le V:=r^2\left((1-r^2)\psi_{\mathrm{alg}}(c)^2
                          +r^2 c(1-c)\right).
\end{equation}
This estimate is useful even very far from $c=1/2$, where
the second derivative of the entropy becomes unbounded.

The theorem \leanid{conj39At_le_25_256} extends the range of
\leanid{SmallRhoV2Core.conj39At_smallRhoV2} from $1/16$ to $25/256$.
On this extension the proof divides the mean interval at
$c=533/10000$ and $29/64$. In the lowest range a power-mean
estimate controls the first square root and~\eqref{eq:var}
controls the other. Section~\ref{subsec:extreme} gives this
argument on a slightly smaller mean interval for every correlation.

For intermediate means the proof uses a signed cubic estimate
(\leanid{Conj39CubicLower.cubic_lower}). On $5/64\le r\le25/256$
we also need to bound a sixth-order remainder near the singularity.
Let $E=\{T_r g\le tc\}$ and
$q=\mathbb P(E)$, where $0\le t\le1$. For $r\le1/9$ the two-function
reverse hypercontractive inequality with both exponents $8/9$
gives~\cite[Corollary~3.3]{MosselEtAl2006}
\[
 (cq)^{9/8}\le \E[\mathbf1_E T_r g]\le tcq.
\]
Thus $cq\le t^8$, including the case $cq=0$. This is the lower-tail
estimate in \leanid{Conj39ThinTail.thin_tail_at}. Applying it at successive thresholds controls the contribution
of the remainder on nested events (\leanid{Conj39ThinTail.s1_gap_clipped}).

Near balance, $|m|\le3/32$ and $m^2+r^2\le1201/65536$.
As in the balanced argument of~\cite[Section~4.2]{JMW2026},
the relevant distinction is whether any one coordinate predicts
the function well. Put $\beta=\max_i|\widehat f(\{i\})|$. For
$\beta\le9/10$ we bound the fourth and sixth moments of $T_r f$.
For $\beta>9/10$ we compare $f$ with a signed coordinate from
which it differs with probability $(1-\beta)/2$. In particular
$\beta=1$ gives exactly the equality case. The proof of
\leanid{zone3_core_ext_25_256} makes this split.

\subsection{Correlations above \texorpdfstring{$33/50$}{33/50}}

For $33/50\le r\le9/10$ the dividing points are
\[
 0.66,\ 0.67,\ 0.68,\ 0.69,\ 0.71,\ 0.74,\ 0.77,\ 0.82,\ 0.90 .
\]
We use the profile conditions (S1)--(S5)
of~\cite[Lemma~4.15 and Proposition~4.16]{JMW2026}. For this range
we verify eight cells, each with its own comparison function.
The hypotheses of \leanid{CellCondsIII} include a two-point
inequality for ordered probabilities, positivity, an induction
step and base cases for functions of at most three active coordinates.
The passage to the Tsallis deficit is a separate comparison
(\leanid{Conj39BridgeIII}). The finite interval calculations bound
derivatives as well as values, so that the inequalities hold
throughout each cell. The theorem \leanid{conj39At_regimeIII}
assembles both signs of the correlation.

For $9/10\le r<1$ we use the profile $S$ of~\cite[Section~4.5, (55)]{JMW2026},
normalized by $S(1/2)=1$. With $d_0=(1-r)/2\le1/20$ the induction
in~\cite[Theorem~4.23]{JMW2026} gives
$\E s_1(T_r g)\ge s_1(d_0) S(c)$. The remaining scalar comparison
is precisely~\cite[Proposition~A.1, (90)]{JMW2026}
\[
 s_1(d_0)(1-S(c))\le s_1(1/2)-s_1(c).
\]
The profile agrees with the normalized Gaussian isoperimetric
profile~\cite{Bobkov1997} on $[1/4,1/2]$. It is linear up to $1/256$,
with a continuously differentiable join between the pieces
\cite[Lemma~4.19]{JMW2026}. Our proof of \leanid{profile_to_deficit_highRho}
bounds the second derivative of the difference on each piece
using $s_1(d_0)\le s_1(1/20)$. Symmetry and vanishing first
derivative at $1/2$ yield strictness off balance. At balance the
equality case comes from~\cite[Theorem~4.17]{JMW2026}.

\section{Reducing the middle interval}
\subsection{Extreme bias at every interior correlation}
\label{subsec:extreme}

The two square roots in the entropy play different roles at extreme
bias. If one label has probability $c\ll1$, a variance estimate for
its square root would lose a factor of order $c^{-3/2}$. For the
other label the corresponding factor stays bounded. We therefore
apply the power-mean inequality to the rare label and reserve the
variance estimate for its complement. This choice gives a single
argument for every interior correlation. Le~\cite[Section~5.1]{Le2026}
applies reverse hypercontractivity to both labels for $c\le23/500$
and $0<r\le1/2$. Ky~\cite[Appendix~E.4.3, Lemma~E.6]{Ky2026}
separates the rarer label at the same threshold $c\le1/20$ as
here, for $0<r\le\sqrt{8/9}$. We give the estimates that extend
this argument to $r<1$.

\begin{theorem}[Extreme bias]
\label{thm:extreme}
Let $0<|\rho|<1$. If $\min(\E[g],1-\E[g])\le1/20$, the inequality in~\eqref{eq:main_ineq} is strict.
\end{theorem}
\begin{proof}
By reflection and exchange of labels take $0<\rho<1$ and $c=\E[g]\le1/20$. A constant has zero information, so suppose $c>0$. Set $s=\rho^2$, $p=1-s/2$. For the two-point space the reverse hypercontractive
inequality~\cite[Theorem~3.2]{MosselEtAl2006} takes the following
form (\leanid{bellmanK_ge_powerMean})
\[
  K_\rho(u,v)\ge\left((u^p+v^p)/2\right)^{1/(2p)}
  \qquad(u,v\ge0),
\]
where $K_\rho$ is defined in~\eqref{eq:bellman_kernel}. The right side is the normalized $\ell^{2p}$ norm of the two square roots. Taking expectations and applying the triangle inequality to that norm gives the induction step for
$\E[\sqrt{T_\rho h}]\ge(\E[h^p])^{1/(2p)}$ for nonnegative $h$. For Boolean $g$ the right side equals $c^{1/(2-s)}$.

Write $L=-\log c$ and $x=Ls/(4-2s)$. Since $\sqrt c\le0.224$ and $\sqrt c\,L\le0.672$, we get
\[
 \sqrt c-\E[\sqrt{T_\rho g}]
 \le\sqrt c\,(1-e^{-x})
 \le\frac{\sqrt c\,Ls}{4-2s+Ls/2}
 \le\frac{0.672s}{4-s/2}
 \le (0.168+0.024s)s.
\]
For the log estimate set $z=\sqrt c$ and $a=\sqrt{1/20}$. The bound $\log(a/z)\le a/z-1$ gives $zL\le z\log20+2(a-z)\le3a$, using $\log20<3$. The exponential estimate follows by differentiating $(2+x)e^{-x}-(2-x)$, which vanishes at zero and has nonnegative derivative. For the penultimate inequality expand $4-s/2=(4-2s)+3s/2$ and use the bounds on $\sqrt c\,L$ and $\sqrt c$ separately. The last step uses $s(1-s)\ge0$.

For the complementary square root, put $y=\sqrt{1-c}$ and
$u=\sqrt{1-T_\rho g}$. Since $\E u^2=y^2$, rationalizing gives
$y-\E u=\E[(y-u)^2]/(2y)\le\mathrm{Var}(T_\rho g)/(2y^3)$.
We can therefore use the variance bound $V$ of
Section~\ref{subsec:regime1}. The first branch of $\psi_{\mathrm{alg}}$ gives $\psi_{\mathrm{alg}}(c)\le(7/10)(2c)^{3/4}\le1/8$, and $2(1-c)^{3/2}\ge1.84$. Hence
\[
 \sqrt{1-c}-\E[\sqrt{1-T_\rho g}]
 \le \frac{V}{2(1-c)^{3/2}}
 \le \frac{s}{1.84}\left(\frac{1-s}{64}+\frac{s}{20}\right)
 \le (0.0085+0.019s)s.
\]
Adding and retaining the first two positive terms in the series
for $\sqrt2-D(\rho)$~\cite[Lemma~4.7(2)]{JMW2026} gives
\[
 s_1(c)-\E[s_1(T_\rho g)]
 \le (0.1765+0.043s)s
 < \sqrt2\left(\frac18+\frac{5s}{128}\right)s
 \le \sqrt2-D(\rho).
\]
Multiplying by two proves the claim.
\end{proof}

Sorting each coordinate fiber preserves the mean and can only
increase the information. For uniqueness we must also know whether
sorting can turn a different extremizer into a coordinate.

\begin{corollary}[Compression]
\label{cor:central}
Fix $0<\rho<1$ and $n\ge1$. The conclusion of Theorem~\ref{thm:main}
at $(n,\rho)$, including its equality characterization, is equivalent
to the strict inequality
\[
  D(\E[f])-\E[D(T_\rho f)]<\sqrt{2}-D(\rho)
\]
for every monotone $f\colon\cube\to\{-1,1\}$ with $0\le\E[f]<9/10$ that is not a signed coordinate.
\end{corollary}
\begin{proof}
For $f=2g-1$ the displayed inequality is the strict form of~\eqref{eq:main_ineq}
divided by two, giving one implication. Conversely, changing the output sign preserves the gap since $D$ is even. Take $\E[f]\ge0$ and apply Theorem~\ref{thm:extreme} when $\E[f]\ge9/10$. Otherwise sort each coordinate fiber so that its larger value lies on the positive side. These compressions take $f$ to a monotone Boolean function of the same mean with no greater expected output $D$. A strict inequality after compression suffices. If the compressed function is a signed coordinate, equality before compression would force equality in compression. By the equality clause of~\cite[Lemma~4.4(1)--(3)]{JMW2026}
(\leanid{QStab.compression_main}), the original function then differs
only by coordinate reflections and is itself a signed coordinate.
Direct substitution gives the converse.
\end{proof}

\subsection{When one coordinate dominates}

The closer $f$ is to a coordinate, the smaller the strict gap
we can expect. We first remove the region of very large degree-one
weight. Throughout the proof of the next theorem $\rho$ is positive,
$Z=T_\rho f$, and the decimal constants are exact rationals.
\begin{theorem}[Large degree-one weight]\label{thm:wide}
Suppose $n\ge1$, $25/256\le\rho\le5/8$, $w=W_1(f)\ge37/40$ and $f$ is not a signed coordinate. If $f$ is monotone or $\rho\le3/10$, then $G_\rho(f)>0$.
\end{theorem}
\begin{proof}
We follow the coordinate split of Ky~\cite[Appendix~E.4.2]{Ky2026}. We use a fourth moment of the error at small correlations and a Bellman estimate on the section at larger correlations.

A large first-level weight could, in principle, be distributed over
many coordinates. The Boolean constraint prevents this here. We
first show that one Fourier coefficient is close to one in absolute
value. The deficit of this coefficient then measures exactly twice
the probability of disagreement with the corresponding signed
coordinate. This gives a scale on which to compare the main term
and the error even as both tend to zero.

The structural principle is that of Friedgut, Kalai and
Naor~\cite{FKN2002}. For the three quantitative bounds we adapt
Javanmard, Mirrokni and Woodruff~\cite[Lemma~4.8(1)]{JMW2026},
who treat balanced monotone functions. The proofs in
\leanid{SmallRhoV2FKN} allow arbitrary means and take the maximum
over absolute values. Write $\beta=\max_i|\hat f(\{i\})|$ and $a=1-\beta$. For $\beta\le0.1$, the bound $1-w\ge0.1435w(w-\beta^2)$ contradicts $w\ge0.925$. For $0.1\le\beta\le0.9$, the estimate $w\le1-\beta+\beta^2$ gives $w\le0.91$. Thus $0<a<0.1$, with positivity following from the exclusion of signed coordinates. The bound $w\le(1-a)^2+a\sqrt{3a}$ and $\sqrt{3a}\le0.194+3.88a$ give $a<0.048$ by checking the endpoints of $[0.048,0.1]$ in the convex quadratic upper bound. In particular $w\le1-1.56a$.

\smallskip\noindent\emph{The range $\rho\le0.3$.}
Choose a signed coordinate $d$ with $\E[df]=1-a$. Write $e=f-d$, $U=T_\rho e$ and $s=\rho^2$. Then $|m|\le a$, so $m^2\le0.05a$. Parseval and self-adjointness give, for $|t|\le1$,
\begin{align*}
 \E[(T_t f)^2]&\le m^2+t^2-1.56(1-t^2)t^2a,\\
 \E[(T_t e)^2]&=\E[(T_t f)^2]-t^2+2t^2a .
\end{align*}
For a coordinate, $Z^2$ is identically $s$. Thus the loss in the
second moment is useful only if the fluctuations of $Z^2$ around
$s$ are small enough. We control those fluctuations by estimating
the fourth moment of the smoothed disagreement.
In particular $\E[Z^2]\le m^2+s-1.41sa$ and $\E[U^2]\le0.104a$. The two-to-four hypercontractive inequality~\cite{Bonami1970,Beckner1975} at $1/\sqrt3$ yields
\[
 \E[U^4]\le \E[(T_{\sqrt3\rho}e)^2]^2
 \le (0.05+2.59s)^2a^2\le0.045sa.
\]
The last step uses $(0.05+2.59s)^2\le0.9s$, verified at the two endpoints by convexity. Since $Z=\rho d+U$, we have $(Z^2-s)^2\le5.6sU^2+3.5U^4$, hence $\E[(Z^2-s)^2]\le0.75sa$.

Put $v=\sqrt{1-s}$, $b=D(\rho)$ and $M=4bv$. For $|z|\le1$, put $u=\sqrt{1-z^2}$ and $c=D(z)$. Rationalizing twice gives
\[
 M(b-c)=z^2-s+(v-u)^2+2v(b-c)^2
 \le z^2-s+1.5(z^2-s)^2 .
\]
Indeed $v+u\ge0.95$ and $b+c\ge2.39$. Also $0.1767M\ge1-2s$ by $v\ge1-s$ and $b\ge1.41-s/2$. Using $\sqrt2-D(m)\ge0.1767m^2$ and taking expectations gives
$M G_\rho(f)\ge (1.41-1.5\cdot0.75)sa-2sm^2>0$.

\smallskip\noindent\emph{The range $0.3\le\rho\le5/8$ for monotone $f$.}
Monotonicity gives a more precise description of the disagreement.
On each fiber the function either follows the chosen coordinate or
is constant. The indicator of the constant fibers has small mean,
so the first-level estimate for rare events applies once more.
Split at a maximizing coordinate, writing $f=h_0+x_i(1-|h_0|)$, where $h_0=(f_++f_-)/2$ is the average of the two sections. Then $g_0=|h_0|$ is Boolean with values in $\{0,1\}$ and mean $a$. Set $t=T_\rho g_0$ and $h=T_\rho h_0$. Since $|h|\le t$, evenness and concavity of $D$ give
\[
 \E_{x_i}D(Z)\ge P(t):=\tfrac12\big[D(t+\rho(1-t))+D(t-\rho(1-t))\big].
\]
The Bellman estimate \leanid{SmallRhoV2HC.W1_le_psiAlg_sq} gives $W_1(g_0)\le\psi_{\rm alg}(a)^2\le a/4$. For the second inequality set $x=(2a)^{1/8}\le0.747$. The second branch of the Bellman bound gives
$2\psi_{\rm alg}(a)\le x^4(1.85x^3-0.72x^8)\le0.707x^4$.
Use $x^3\le0.747^2x$ and the lower tangent to $x^8$ at $0.747$. Consequently
\[
 \E[t^2]\le a(0.048+0.25s+0.75s^2)<aCs,\qquad
 C=\begin{cases}0.86&\rho\le0.4,\\0.79&\rho>0.4.\end{cases}
\]
The strict comparisons follow by checking the endpoints of each interval.

We use the second-order comparison of Ky~\cite[Appendix~E.4.2]{Ky2026},
expressed in our normalization of $D$.
Write $p=\sqrt{(1+\rho)/2}$, $q=\sqrt{(1-\rho)/2}$, $N=4pq(p+q)$ and $K=s/N$. The square-root terms in $P$ give
\[
 P(t)\ge D(\rho)+Kt-\big[(1-t)A+tB\big]t^2,\quad
 A=\frac{1+s}{32}(p^{-3}+q^{-3}),\quad B=D(\rho)-1+K.
\]
Indeed for $u=\sqrt{(1-t)y^2+tz^2}$, with $y>0$ and $z\ge0$, the loss below the tangent is $t^2(z^2-y^2)^2/(2y(y+u)^2)$. Use $u\ge(1-t)y+tz$ and convexity of the reciprocal square. Sum over $y\in\{p,q\}$ and $z\in\{0,1\}$ and divide by two.

Both $CNA$ and $CNB$ are at most one. For the first, use
$NA=(1+s)(1+2pq)(1-pq)/(8p^2q^2)$, $4p^2q^2=1-s$ and $(1+2pq)(1-pq)\le1.09$ since $pq\ge0.39$. For the second, $NB=1+2x^3+x^4$ with $x=p+q-1\in[0,0.4]$. Thus $CN(\E[D(Z)]-D(\rho))\ge Csa-\E[t^2]>0$. This proves the claim since $D(m)\le\sqrt2$.
\end{proof}

Consequently, the remaining monotone functions satisfy $w<37/40$.
The importance of this separation is uniformity. The next argument
uses one set of coefficients for a whole interval of means. It no
longer has to distinguish a coordinate from functions that disagree
with it on an arbitrarily small fraction of the cube.

\section{Continuation below the Bellman endpoint}
\label{app:weighted}

We now vary the correlation while keeping the Boolean function
fixed. The desired inequality compares two values at each correlation.
The argument below asks a more local question. If the two curves
meet, in which direction can they cross? We will only need a
derivative estimate at a hypothetical contact. There the value of
the unknown curve is prescribed, and the differential inequality
becomes a scalar inequality. Le~\cite[Proposition~4 and Section~5.4]{Le2026}
uses this downward continuation from $493/1000$. We start at $5/8$
and use a strengthened comparison, following the contact argument
in Ky~\cite[Appendices~E.3 and E.5]{Ky2026}.

Fix a monotone $f$ with $0\le m<9/10$ and $w=W_1(f)<37/40$.
Constants are already strict, so we take $f$ nonconstant. For
$0<r<1$ the kernel assigns positive mass to every vertex and hence
$-1<T_r f<1$ pointwise. This makes $d$ differentiable. All
parameters chosen from $m$ and $w$ below are held fixed as $r$ varies.

\subsection{The quantitative endpoint}

In this section let $U$ denote the original profile $U_0$ at $r_*=5/8$. The function used
in the induction dominates $U$ below the join and agrees with it
above. Applying the bound of Section~\ref{sec:induction} to $g$ and
its reflected complement gives
\begin{equation}\label{eq:anchor}
 \E D(T_{r_*}f)\ge U((1-m)/2)+U((1+m)/2).
\end{equation}
The formal proof \leanid{Conj39B17cProfile.profile} retains this
bound. We adapt Ky's quartic comparison~\cite[Lemma~E.4]{Ky2026}.
Ky starts at $16/25$ and includes a term $m^2/1000$ in the relative
correction even at zero correlation. Here the correction vanishes
at zero, and the endpoint weight $\theta\ge0$ is constant on each
interval of means. Put
\[
 H(r)=\delta(r)\bigl(1-\theta(r/r_*)^4\bigr).
\]
When $\theta=0$, strictness at $r_*$ already gives $d(r_*)<H(r_*)$.
For $\theta>0$ a sufficient condition is
\begin{equation}\label{eq:margin}
 G(m;\theta):=U((1-m)/2)+U((1+m)/2)-D(m)
              +(\sqrt2-D(r_*))(1-\theta)>0.
\end{equation}
There is a tradeoff in the choice of $\theta$. Increasing it makes
the endpoint inequality harder, since $H(r_*)$ decreases. In the
interior, however, the product rule contributes the negative term
$-4\theta(r/r_*)^4\delta(r)$ to $rH'(r)$. This improves the slope
comparison at a contact, where the lower bound for $d'$ must itself
be evaluated at the smaller value $d=H$. The scalar test below
accounts for both changes. The fourth power also preserves the
leading quadratic behavior at zero.

\subsection{Entropy production}\label{app:contact}

Differentiating the information produces differences across edges
of the cube. To compare these with the information itself we remove
the tangent at the mean. Its linear term averages to zero, while the
remaining convex function is nonnegative at every posterior value.

Write $\psi(x)=1-D(x)/\sqrt2$ and
$V(x)=\psi(x)-\psi(m)-\psi'(m)(x-m)$. Since $\E Z=m$,
$\E V(Z)=d(r)$. In Ky's production inequality~\cite[Lemma~E.2,
(E.8)--(E.9)]{Ky2026}, the change of variable has derivative
$\sqrt{\psi''}$. We realize the same change of variable geometrically.
Let $F(x)$ be increasing signed arc length along
\[
 \gamma(x)=\sqrt2\bigl((1+x)^{1/4},(1-x)^{1/4}\bigr),
 \qquad -1<x<1,
\]
with $F(m)=0$. Indeed,
$\|\gamma'(x)\|^2=((1+x)^{-3/2}+(1-x)^{-3/2})/8=\psi''(x)$.
This representation lets us bound length from below by adding
finitely many chord lengths. For $x<y$, the
squared chord length is at most $(y-x)(\psi'(y)-\psi'(x))$.
Indeed for $a,b>0$ the difference between
$(a^4-b^4)(1/(4b^2)-1/(4a^2))$ and $2(a-b)^2$ is
\[
 \frac{(a-b)^4(a^2+4ab+b^2)}{4a^2b^2}.
\]
Apply this to the two fourth-root pairs. For a partition of $[x,y]$,
Cauchy--Schwarz gives the same bound for the square of the
polygonal length. Taking a supremum proves it for $F(y)-F(x)$.

Write $\Delta_i h(x)=h(x)-h(x^{(i)})$, where $x^{(i)}$ reverses
the $i$th sign. Since $r\partial_r Z$ multiplies each Fourier
coefficient of $Z$ by its degree, differentiation gives
\begin{equation}\label{eq:edge}
 r d'(r)=\tfrac14\sum_i\E[\Delta_i Z\,\Delta_i(\psi'(Z))]
 \ge \mathcal E(F(Z)),\qquad
 \mathcal E(h)=\tfrac14\sum_i\E[(\Delta_i h)^2].
\end{equation}
The advantage of the change of variable is that the right side is
a quadratic energy. Fourier analysis can compare this energy to a
covariance, and a polygonal path gives a lower bound for the length
appearing in that covariance. We are therefore free to choose a
different finite chain for each pair $(m,x)$ without differentiating
the chosen chain.

The next lemma adapts the pointwise comparison
in~\cite[(E.14)]{Ky2026}. We use the length of a chain in place of
the full arc length and group the Fourier penalty in (E.9) into
degree one and degrees at least two.

\begin{lemma}[Production estimate]\label{lem:energy}
Take $b,\eta\ge0$, $b^2/2+c\ge0$, $\ell^2\le m^2$, $A\ge w$.
Here $b,c$ are scalar coefficients. Suppose for each $x\in(-1,1)$
with $x\ne m$ there is an ordered chain from $m$ to $x$ of length
$t$ on $\gamma$ such that
\begin{equation}\label{eq:witness}
 \alpha V(x)+\eta V(x)^2\le2b|x-m|t+c(x-m)^2.
\end{equation}
For $s=r^2$ put
\[
 L=(b^2+c)A+s(b^2/2+c)(1-\ell^2-A).
\]
Then $r d'(r)\ge\alpha d(r)+\eta d(r)^2-sL$.
\end{lemma}
\begin{proof}
We have $|x-m|t\le(x-m)(F(x)-F(m))$. The inequality also holds
with both sides zero at $x=m$. Put $h=F(Z)$. Taking expectations
in~\eqref{eq:witness} and using $\eta\ge0$ gives
\[
 \alpha d+\eta d^2\le 2b\,\mathrm{Cov}(Z,h)+c\,\mathrm{Var}(Z).
\]
Since $\mathcal E(h)=\sum_S |S|\widehat h(S)^2$, completing
squares with weight one at degree one and two above degree one gives
\[
 2b\,\mathrm{Cov}(Z,h)\le\mathcal E(h)+
             \tfrac12 b^2(\mathrm{Var}(Z)+W_1(Z)).
\]
Use~\eqref{eq:edge}, $W_1(Z)=sw$ and
$\mathrm{Var}(Z)\le sw+s^2(1-m^2-w)$. The coefficient of
$\mathrm{Var}(Z)$ is nonnegative. After substitution the coefficient
of $w$ is $s[b^2/2+(1-s)(b^2/2+c)]\ge0$. We can therefore
replace $w$ by $A$ and $m^2$ by $\ell^2$.
\end{proof}

\subsection{Excluding the last contact}

The only dependence on the individual function left in the
production estimate is through its information, its mean and an
upper bound for its first-level weight. At a contact with $H$ the
first of these is known. We eliminate the square roots in the other
side of the slope comparison by using the normalized entropy of a
coordinate as the independent variable. The polynomial below is the
resulting lower bound on the difference of slopes, multiplied by a
positive factor. It is the counterpart of Ky's
test~\cite[(E.15)]{Ky2026} for our choice of $H$.

\begin{theorem}[Scalar criterion]\label{thm:rows}
Suppose the hypotheses of Lemma~\ref{lem:energy} hold and either
$\theta=0$ or $\theta>0$ with~\eqref{eq:margin}. For
$1887/2000\le u<1$ put $s=4u^2(1-u^2)$, $z=\theta(8/5)^4s^2$
and take $L$ as in the lemma. Suppose
\begin{equation}\label{eq:poly}
 \begin{aligned}
 P(u)=(2u^2-1)\big[&\alpha(1-z)+\eta(1-u)(1-z)^2+4z\\
                    &-4u^2(1+u)L\big]-u(1+u)(1-z)>0 .
 \end{aligned}
\end{equation}
Then $d(r)<\delta(r)$ for all $25/256<r<5/8$.
\end{theorem}
\begin{proof}
By~\eqref{eq:anchor} and the choice of $\theta$, $d(r_*)<H(r_*)$.
A failure at $r_0$ would imply $d(r_0)\ge\delta(r_0)\ge H(r_0)$.
Continuity gives a last point $r\in[r_0,r_*)$ with $d(r)=H(r)$.
Immediately to its right $d-H$ is negative, so $d'(r)\le H'(r)$.

Set $u=1-\delta(r)=D(r)/\sqrt2$. Since
$u^2=(1+\sqrt{1-r^2})/2$, the bound $r\le5/8$ gives
$1887/2000\le u<1$. In particular $2u^2-1>0$. We have
\[
 s=r^2,\qquad r\delta'(r)=\delta(r)\frac{u(1+u)}{2u^2-1},
 \qquad rH'(r)=r\delta'(r)(1-z)-4\delta(r)z .
\]
Consequently
\[
 P(u)=\frac{2u^2-1}{\delta(r)}
       \left(\alpha H(r)+\eta H(r)^2-r^2 L-rH'(r)\right).
\]
By the lemma and~\eqref{eq:poly}, $rd'(r)>rH'(r)$, a contradiction.
\end{proof}

\section{Checking the scalar inequalities}\label{sec:rowcertificate}

The scalar criterion separates the variables in a useful way.
For a fixed mean, the chain inequality must hold for every possible
posterior value, whereas the rate inequality must hold for every
correlation. We can check these two requirements separately as
long as they use the same coefficients. The remaining freedom is
to let those coefficients depend on the mean.

The file \leanid{CERTIFICATES.md} in the archive gives the exact
parameters and links each row to its proof. The table partitions $[0,9/10]$ into 71 closed mean
intervals $[\ell,h]$ with disjoint interiors. Each row gives
$(\theta,b,c,\ell,A,\alpha,\eta)$ for the entire interval. The
first 17 intervals, ending at $1/2$, use $\theta=0$. The next 54
use positive weights. Two consecutive rows illustrate the transition.

\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$[\ell,h]$ & $\theta$ & $b$ & $c$ & $A$ & $\alpha$ & $\eta$\\
\midrule
$[0.495,0.5]$ & $0$ & $0.786$ & $-0.276$ & $0.505$ & $3.497$ & $1.444$\\
$[0.5,0.51]$ & $0.00301$ & $0.784607$ & $-0.280187$ & $0.5$ & $3.444743$ & $1.426369$\\
\bottomrule
\end{tabular}
\end{center}

For example, in the second row the comparison value at $r_*$ is
$0.99699\,\delta(r_*)$. The endpoint calculation must justify this
reduction even at $m=1/2$. Each row has its own proof, so either
row applies at a shared endpoint. All entries are rational.

\subsection{The first Fourier level}
Write $m=\mathbb E f$, $w=W_1(f)$ and $\tau=1-\ell$. In the remaining
case $w<37/40$. Following Ky~\cite[Lemma~E.3]{Ky2026}, put
$f_{\mathrm{odd}}(x)=(f(x)-f(-x))/2$. This projection preserves all
degree-one coefficients. Since it takes values in $\{-1,0,1\}$,
\[
 w\le \E f_{\mathrm{odd}}^2=\E|f_{\mathrm{odd}}|
 =\mathbb P(f(X)\ne f(-X))\le 2\mathbb P(f(X)=-1)=1-m\le\tau.
\]
The reason to sharpen this estimate is visible in
Lemma~\ref{lem:energy}. Increasing $A$ increases the term subtracted
from the production bound. In particular a bound sufficient to
exclude a coordinate can still be too weak to exclude a contact.
We obtain more information from the distribution of the linear
part of $f$. Its variance alone says nothing about how often it is
large, but its characteristic function factors over the independent
signs of the cube.

For the stronger bounds we use the following characteristic-function
test of Ky~\cite[Appendix~E.2.1, (E.10)--(E.13)]{Ky2026}. We use
a different set of rows and adapt the mesh to each row. Each supplies integers
$M,k>0$, $l,B\ge0$, $y,z$ and pairs $(T_j,C_j)$ with rational
$0\le T_j\le 1.74k/M$. The checks are
\begin{align*}
 \max(0,Mx-l)&\le z+B x^2+\sum_j C_j\cos(T_jx) \qquad(x\ge0),\\
 z+B+\sum_j d_j&\le y,\qquad
 d_j=\begin{cases}
 0 & C_j<0,\ T_jM\le 1.57 k,\\
 |C_j|\exp(-T_j^2/2)&\text{otherwise}.
 \end{cases}
\end{align*}
They imply $w\le \max(k\tau,y+l\tau)^2/M^2$. Indeed, if
$\sqrt w> k\tau/M$, let $S$ be the degree-one projection of $f$
divided by $\sqrt w$. Every coefficient of $S$ has absolute value
at most $(1-m)/\sqrt w\le M/k$, by subtracting the constant $1$
before taking the Fourier coefficient. Hence
$\mathbb E\cos(T_j S)$ is a product of cosines with arguments in
$[-1.74,1.74]$. The bound $|\cos v|\le\exp(-v^2/2)$ on this interval
and nonnegativity on $[-1.57,1.57]$ give
$C_j\mathbb E\cos(T_j S)\le d_j$. The cosine bound follows by
integrating $\tan v\ge v$ up to $\pi/2$ on the positive half-axis.
Beyond $\pi/2$ the absolute cosine is at most $1.74-\pi/2<0.17$,
less than $\exp(-1.74^2/2)$. Since $S$ is odd,
$\mathbb E(f_{\mathrm{odd}}S)=\sqrt w$. Use
$M f_{\mathrm{odd}}S\le l|f_{\mathrm{odd}}|+\max(0,M|S|-l)$ and $\mathbb E S^2=1$ to conclude.

For the pointwise test the right side has second derivative bounded
above by $K=2B+\sum_j |C_j|T_j^2$. On a mesh interval of width
$\Delta$, we require a margin of $K\Delta^2/8$ at both endpoints.
Linear interpolation and convexity of the positive part then give
the inequality on the interval. Beyond the last knot a value and
slope comparison with $z+Bx^2-\sum_j|C_j|$ suffices, since $B\ge0$.

In \leanid{Conj39FourierRows} the $53$ strengthened first-level
bounds use $18$ distinct characteristic-function rows. Their meshes contain $919$ intervals
in total. The endpoints are multiples of $1/256$, and each interval
uses its own width in the curvature bound. For example, the first row
uses $16$ intervals on $[0,2]$, with a width of $1/32$ on the
first interval and a quadratic tail bound beyond $2$.

At a mesh point a cosine argument has the form $v=n/256000$.
For $0\le n\le 26214400$, put $Q=2(256000\cdot 2^{24})^2$ and use
\[
 A_0=2Q-n^2,\qquad
 A_{j+1}=\left\lfloor 2(A_j-Q)^2/Q\right\rfloor .
\]
Then $A_0/Q-1=1-(v/2^{24})^2/2$. The initial error is at most
$(v/2^{24})^4/24$. Each doubling multiplies the error by at most
four and adds at most $1/Q$, since the values $A_j/Q-1$ stay in
$[-1,1]$. After $24$ doublings the error is at most $1/50000000$.
Rounding down to the $10^{-9}$ grid and allowing $21$ grid units
on either side gives an enclosure. Outside the certified argument
range the checker uses $[-1,1]$. To bound $\exp(-a)$ from above,
the checker rounds the successive terms of the exponential series
for $a\ge0$ down on the same grid through degree $27$ and takes
the reciprocal of their sum with upward rounding. The cosine
enclosure and the interpolation step are justified in
\leanid{Conj39CosineGrid.approx_spec} and \leanid{Conj39CosineMesh.mesh}.

\subsection{Pointwise comparison by chains}
The shortest certificate for~\eqref{eq:witness} uses the chord
joining the two endpoints. This is especially effective near $x=m$,
where both sides vanish to second order. Dividing out their common
quadratic factor avoids comparing two small numbers by subtraction.
Farther from the diagonal a single chord may underestimate the arc
length too severely. Inserting intermediate points increases the
polygonal length by the triangle inequality, strengthening the
right side of~\eqref{eq:witness} without changing any coefficient
in the rate estimate.

We retain Ky's convex upper bound for the normalized remainder
$J$~\cite[Appendix~E.3.1]{Ky2026}. The lower bound is where the two
calculations differ. Ky encloses the integral defining $F$ to
bound its secant slope. Here the fourth-root coordinates give
a lower bound for each segment by algebra alone.

For $x\ne m$ put $s=|x-m|$. Rationalizing both square-root
remainders gives $V(x)=s^2 J(m,x)$ with
\[
 J(m,x)=\sum_{\sigma=\pm1}
 \frac{1}{4\sqrt{1+\sigma m}
   (\sqrt{1+\sigma m}+\sqrt{1+\sigma x})^2}.
\]
Each summand is log-convex, since its logarithm is a constant
minus positive multiples of logarithms of positive concave functions.
Continuity extends convexity to $x=\pm1$. Thus the bilinear interpolant
$J^+$ of four corner upper bounds dominates $J$ on each rectangle.

The chord from $p$ to $q$ has length
$|q-p|\sqrt{2(g_+^2+g_-^2)}$, where
\[
 g_\sigma=\frac{1}{(a^{1/4}+d^{1/4})(\sqrt a+\sqrt d)},\qquad
 a=1+\sigma p,\quad d=1+\sigma q.
\]
The plus term decreases in both endpoints and the minus term
increases. Evaluating them at their respective minimizing corners
yields a lower slope $L$. On rectangles using one chord the check is
\[
 2bL+c\ge\alpha J_{\max}+\eta s_{\max}^2J_{\max}^2 .
\]
Here the maxima are over the corners using upper enclosures.
Otherwise all the fixed increasing knots lie strictly between the
two endpoint intervals. Summing each segment width times its lower
slope yields an affine lower bound $T$ on the chain length.
In this case $s$ is affine as well. We check
\[
 2bT+cs-\alpha s J^+-\eta s^3(J^+)^2\ge0.
\]
For each coordinate use its two nonnegative barycentric weights.
Represent each bilinear quantity by its four corner values times
the corresponding products of weights. Multiply terms of lower
degree by powers of the two weight sums, both equal to one, to make
the expression homogeneous of degree five in each pair. All 36
coefficients are checked to be nonnegative by integer convolution,
so the polynomial is nonnegative throughout the rectangle by the
Bernstein coefficient criterion~\cite{Garloff1986}.
The table has $b,\alpha,\eta\ge0$. Thus substituting the
lower bound $T$ and the upper bound $J^+$ is valid. Multiplying by
$s$ gives~\eqref{eq:witness}. The one-chord test instead uses multiplication
by $s^2$.

We use outward rounding as in interval
arithmetic~\cite{MooreKearfottCloud2009}. The checker verifies root
enclosures by integer square comparisons on a $2^{-48}$ grid. For a slope
lower bound it needs upper bounds on roots in denominators.
For an upper bound on $J$ it uses lower bounds on those roots.

The mean intervals contain $6\,778$ single-chord rectangles and
$39\,767$ rectangles with interior knots. Each interior segment
contributes its certified slope times its length, rounded down to
a multiple of $2^{-48}$ before summation. The binary partition
passes both endpoints of each coordinate from parent to children.
At a split the two children share the cut coordinate, so the
closed boxes cover the parent even at the cut. The $46\,545$
leaves are grouped into $8\,131$ kernel decisions. The soundness
theorem for the integer tests and the two joining lemmas then
give the required inequality for every admissible point.

\subsection{The weighted endpoint}
For a fixed choice of $\theta$, the only part of the endpoint
comparison that varies with the mean is the difference between the
Bellman lower bound and the initial entropy in signed coordinates.
Proving that this difference is increasing locates the worst case
at the left endpoint. This reduces a continuum of strict comparisons
to one value per weighted interval.

Set $\varphi(m)=U((1-m)/2)+U((1+m)/2)-D(m)$. The difference $G-\varphi$
is constant on each strip. The Lean proof encloses $\varphi'$ on $64$
initial intervals partitioning $[1/2,9/10]$. Whenever an enclosure
fails to certify strict positivity, the checker bisects and tests
both halves, allowing up to seven levels of subdivision. The
resulting positivity proof makes $\varphi$ nondecreasing throughout this
range. It remains to verify $G(\ell;\theta)>0$ at the left endpoint of
each of the $54$ weighted strips. At a shared endpoint each strip
uses its own value of $\theta$. These two steps are
\leanid{g_monotoneOn} and \leanid{margin_weightedStrip} in
\leanid{Conj39AdaptiveMargin}.

The scalar calculation uses the very same profile as the Bellman
proof. The equality \leanid{profile_agrees} in the module for the
weighted interval is proved by reflexivity. This matters because
a nearby profile could still satisfy every derivative check but
fail to give~\eqref{eq:anchor}.

\subsection{The rate polynomial}

A last contact can occur at any interior correlation, so a list
of positive values of the rate polynomial would be inconclusive.
As in Ky's alternative check of (E.15)~\cite[Appendix~E.6.2]{Ky2026},
we use a shifted Bernstein basis~\cite{Garloff1986} whose elements
have a known sign throughout the interval. The identities for
our 71 intervals are proved in \leanid{Conj39RateCertificates}.

Let $v=1887/2000$. For each row the formal proof expands
the expression in~\eqref{eq:poly} in the form
\[
 P(u)=\sum_{i=0}^{N}p_i (u-v)^i(1-u)^{N-i}
\]
with positive rational $p_i$. The degree used is $N=9$ for the
first 17 rows and $N=19$ for the remaining 54. Lean proves the
polynomial identities by ring normalization. The term $i=0$ is
strictly positive for $v\le u<1$, and every other term is
nonnegative. Thus the test includes $u=v$ and does not require
a uniform positive lower bound as $u$ approaches one.

\subsection{Conclusion of the proof}
The choice of a row depends only on the mean of the original
function. In particular it stays fixed as the correlation varies
in the last-contact argument. This is why neither continuity of
the coefficients across rows nor a single common comparison curve
for all means is required.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $25/256<r<5/8$, Corollary~\ref{cor:central} reduces the
claim to monotone sign functions of mean in $[0,9/10)$ other
than signed coordinates. Theorem~\ref{thm:wide} handles
$W_1(f)\ge37/40$. Otherwise take a row containing $m$.
The first-level bound gives $W_1(f)\le A$. The rectangle checks
give~\eqref{eq:witness}, the weighted rows satisfy~\eqref{eq:margin},
and the polynomial comparison gives~\eqref{eq:poly}.
Theorem~\ref{thm:rows} yields the required strictness.
Section~\ref{sec:induction} describes the other ranges, including
both ends of this open interval. Reflection returns the result for
negative correlation. Direct substitution gives the converse
equality implication.
\end{proof}

\section{Formalization and verification}\label{sec:verification}

The formal counterpart of Theorem~\ref{thm:main} is \leanid{conj39 : MflConj39.Conj39Statement}
in \leanid{Lib/Conj39.lean}. For $x,y\in\bcube$ (identified with $\cube$ via $x_i\mapsto 2x_i-1$), the
transition kernel in the statement is
\[
  K_\rho^{(n)}(x,y)=
  \prod_{i=1}^n\left(\frac{1+\rho}{2}\mathbf{1}_{x_i=y_i}
                    +\frac{1-\rho}{2}\mathbf{1}_{x_i\ne y_i}\right).
\]
Thus the expression compared with the coordinate value is exactly
\[
 b\left(2^{-n}\sum_x g(x)\right)
 -2^{-n}\sum_x b\left(\sum_y K_\rho^{(n)}(x,y)g(y)\right).
\]
We identify Boolean values with their indicators in the sums. The supplementary \leanid{Review.lean}
spells out the entropy and the finite sums separately, quantifies over
every Boolean function, and proves the equivalence with the library
statement. Its final theorem applies the main result to this second
formulation.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical step & Lean declaration\\
\midrule
Signed normalization and compression & \leanid{Conj39Central.conj39At_iff_central}\\
Large degree-one weight & \leanid{Conj39NearQuadratic.monotone_high_weight}\\
Endpoint lower bound & \leanid{Conj39B17cProfile.profile}\\
Production estimate & \leanid{Conj39KyEnergy.production_central}\\
Integer tests for rectangles & \leanid{Conj39WitnessCert.checkRect_sound}\\
Joining the rectangles & \leanid{Conj39WitnessCover.joinM} and \leanid{joinX}\\
Monotonicity of the endpoint bound & \leanid{Conj39AdaptiveMargin.g_monotoneOn}\\
Cover of the mean interval & \leanid{Conj39RowAssembly.cover}\\
Both signs of the correlation & \leanid{Conj39Rows.signed_band}\\
Expanded theorem & \leanid{TsallisReview.audited}\\
\bottomrule
\end{tabular}
\end{center}

For the pointwise estimate, \leanid{Conj39WitnessBinary.sound}
lifts an integer comparison to a universally quantified assertion on
one rectangle. The rule \leanid{Conj39WitnessCover.of_check}
propagates this assertion through the subdivision by induction on
the tree, applying the two joining lemmas at internal vertices.
The finite decisions use \texttt{decide +kernel}. The generated
terms supply both the tree and the proofs of its numerical
conditions. The proof requires no assumption about the optimization
procedures used to find these terms.

\paragraph{Reproduction.}
The standalone Lean~4~\cite{deMouraUllrich2021} and
Mathlib~\cite{mathlib2020} archive is available at
\url{https://github.com/jrobert1430-cyber/conj39-lean}. It pins
Lean~4.36.0 in \leanid{lean-toolchain} and Mathlib in
\leanid{lake-manifest.json}. From its root, \texttt{python3 verify.py}
builds and checks both formulations and their axioms, and
\texttt{lake env lean Review.lean} checks the expanded formulation.
\auditstatus{}

\paragraph{Attribution and assistance.}
The development uses \leanid{QStab} and \leanid{YuHalf} from the
\href{https://github.com/google-research/symmetric-q-stability-lean}{formalization
of symmetric $q$-stability} by Javanmard, Mirrokni and
Woodruff~\cite[Appendix~L.1, Table~10]{JMW2026}.
The archive identifies the upstream files in \leanid{NOTICE} and
includes the Apache 2.0 license.
AI assistants contributed to the mathematical arguments,
certificate search, Lean source, debugging, and preparation of this
manuscript. Wolfram Language was used for selected arithmetic
cross-checks. The scope of the formal verification is the mathematical
statement in \leanid{Lib/Conj39Statement.lean} and its expanded equivalent.

\clearpage
{\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \oldthebibliography{#1}%
  \setlength{\itemsep}{2pt plus 1pt}%
  \setlength{\parskip}{0pt}%
}
\bibliographystyle{plain}
\bibliography{refs}}

\begin{thebibliography}{10}

\bibitem{AnantharamEtAl2017}
Venkat Anantharam, Andrej Bogdanov, Amit Chakrabarti, T.~S. Jayram, and Chandra Nair.
\newblock A conjecture regarding optimality of the dictator function under {Hellinger} distance.
\newblock In {\em Information Theory and Applications Workshop ({ITA})}, San Diego, CA, 2017.
\newblock \href{https://chandra.ie.cuhk.edu.hk/pub/papers/HC/hel-conj.pdf}{Author manuscript}.

\bibitem{Beckner1975}
William Beckner.
\newblock Inequalities in {Fourier} analysis.
\newblock {\em Annals of Mathematics}, 102(1):159--182, 1975.
\newblock \url{https://doi.org/10.2307/1970980}.

\bibitem{Bobkov1997}
Sergey~G. Bobkov.
\newblock An isoperimetric inequality on the discrete cube, and an elementary proof of the isoperimetric inequality in {Gauss} space.
\newblock {\em The Annals of Probability}, 25(1):206--214, 1997.
\newblock \url{https://doi.org/10.1214/aop/1024404285}.

\bibitem{Bonami1970}
Aline Bonami.
\newblock {\'{E}}tude des coefficients de {Fourier} des fonctions de {$L^p(G)$}.
\newblock {\em Annales de l'Institut Fourier}, 20(2):335--402, 1970.
\newblock \url{https://doi.org/10.5802/aif.357}.

\bibitem{Borell1982}
Christer Borell.
\newblock Positivity improving operators and hypercontractivity.
\newblock {\em Mathematische Zeitschrift}, 180(2):225--234, 1982.
\newblock \url{https://doi.org/10.1007/BF01318906}.

\bibitem{Chang2002}
Mei-Chu Chang.
\newblock A polynomial bound in {Freiman}'s theorem.
\newblock {\em Duke Mathematical Journal}, 113(3):399--419, 2002.
\newblock \url{https://doi.org/10.1215/S0012-7094-02-11331-3}.

\bibitem{ChenWatanabeYu2026}
Jun Chen, Shun Watanabe, and Lei Yu.
\newblock Symmetric noise stability on the hypercube: Order $1/2$, 2026.
\newblock Preprint, \href{https://arxiv.org/abs/2612.13118}{arXiv:2612.13118} [cs.IT].

\bibitem{ChenEtAl2026}
Zijie Chen, Amin Gohari, Adel Javanmard, Honghao Lin, Vahab Mirrokni, Chandra Nair, and David~P. Woodruff.
\newblock A proof of the most informative {Boolean} function conjecture, 2026.
\newblock Preprint, \href{https://arxiv.org/abs/2609.24931}{arXiv:2609.24931} [cs.DS].

\bibitem{CourtadeKumar2014}
Thomas~A. Courtade and Gowtham~R. Kumar.
\newblock Which {Boolean} functions maximize mutual information on noisy inputs?
\newblock {\em IEEE Transactions on Information Theory}, 60(8):4515--4525, 2014.
\newblock \url{https://doi.org/10.1109/TIT.2014.2326877}.

\bibitem{deMouraUllrich2021}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {Lean~4} theorem prover and programming language.
\newblock In Andr{\'e} Platzer and Geoff Sutcliffe, editors, {\em Automated Deduction---{CADE} 28}, volume 12699 of {\em Lecture Notes in Computer Science}, pages 625--635, Cham, 2021. Springer.
\newblock \url{https://doi.org/10.1007/978-3-030-79876-5_37}.

\bibitem{FKN2002}
Ehud Friedgut, Gil Kalai, and Assaf Naor.
\newblock {Boolean} functions whose {Fourier} transform is concentrated on the first two levels.
\newblock {\em Advances in Applied Mathematics}, 29(3):427--437, 2002.
\newblock \url{https://doi.org/10.1016/S0196-8858(02)00024-6}.

\bibitem{Garloff1986}
J{\"u}rgen Garloff.
\newblock Convergent bounds for the range of multivariate polynomials.
\newblock In Karl Nickel, editor, {\em Interval Mathematics 1985}, volume 212 of {\em Lecture Notes in Computer Science}, pages 37--56, Berlin, Heidelberg, 1986. Springer.
\newblock \url{https://doi.org/10.1007/3-540-16437-5_5}.

\bibitem{JMW2026}
Adel Javanmard, Vahab Mirrokni, and David~P. Woodruff.
\newblock A proof of the symmetric $q$-stability conjecture for {Boolean} functions on $[1/2, 9]$, 2026.
\newblock Preprint, \href{https://arxiv.org/abs/2612.11578}{arXiv:2612.11578} [cs.IT].

\bibitem{Ky2026}
Vu~Khac Ky.
\newblock A proof of the asymmetric half-order noise stability conjecture on the {Boolean} cube, 2026.
\newblock Preprint, \href{https://arxiv.org/abs/2612.22557}{arXiv:2612.22557} [cs.IT].

\bibitem{KyTran2026}
Vu~Khac Ky and Tuan Tran.
\newblock Dictators are most informative, 2026.
\newblock Preprint, \href{https://arxiv.org/abs/2609.24184}{arXiv:2609.24184} [cs.IT].

\bibitem{Le2026}
Linh V.~H. Le.
\newblock The arbitrary-mean order-$1/2$ {Tsallis} mutual information inequality on the {Boolean} cube, 2026.
\newblock Preprint, \href{https://arxiv.org/abs/2612.19222}{arXiv:2612.19222} [cs.IT].

\bibitem{LeExtended2026}
Linh V.~H. Le.
\newblock Arbitrary-mean order-$1/2$ {Tsallis}, symmetric {$\Phi$}-entropy, and {Courtade--Kumar} stability on the {Boolean} cube and {Gaussian} space, 2026.
\newblock Preprint, \href{https://hexagonmath.org/2612.02013v2}{Hexagon 2612.02013v2}, 14 December.

\bibitem{LiMedard2021}
Jiange Li and Muriel M{\'e}dard.
\newblock {Boolean} functions: Noise stability, non-interactive correlation distillation, and mutual information.
\newblock {\em IEEE Transactions on Information Theory}, 67(2):778--789, 2021.
\newblock \url{https://doi.org/10.1109/TIT.2020.3041028}.

\bibitem{MahdavifarBeirami2026}
Hessam Mahdavifar and Ahmad Beirami.
\newblock The most informative bit and beyond: A proof of the {Courtade--Kumar} conjecture and multibit extensions, 2026.
\newblock Preprint, \href{https://arxiv.org/abs/2609.26444}{arXiv:2609.26444} [cs.IT].

\bibitem{MooreKearfottCloud2009}
Ramon~E. Moore, R.~Baker Kearfott, and Michael~J. Cloud.
\newblock {\em Introduction to Interval Analysis}.
\newblock Society for Industrial and Applied Mathematics, Philadelphia, PA, 2009.
\newblock \url{https://doi.org/10.1137/1.9780898717716}.

\bibitem{MosselEtAl2006}
Elchanan Mossel, Ryan O'Donnell, Oded Regev, Jeffrey~E. Steif, and Benny Sudakov.
\newblock Non-interactive correlation distillation, inhomogeneous {Markov} chains, and the reverse {Bonami--Beckner} inequality.
\newblock {\em Israel Journal of Mathematics}, 154:299--336, 2006.
\newblock \url{https://doi.org/10.1007/BF02773611}.

\bibitem{ODonnell2014}
Ryan O'Donnell.
\newblock {\em Analysis of {Boolean} Functions}.
\newblock Cambridge University Press, Cambridge, 2014.
\newblock \url{https://doi.org/10.1017/CBO9781139814782}.

\bibitem{Samorodnitsky2016}
Alex Samorodnitsky.
\newblock On the entropy of a noisy function.
\newblock {\em IEEE Transactions on Information Theory}, 62(10):5446--5464, 2016.
\newblock \url{https://doi.org/10.1109/TIT.2016.2584625}. Theorem numbering follows \href{https://arxiv.org/abs/1508.01464}{arXiv:1508.01464}.

\bibitem{mathlib2020}
{The mathlib Community}.
\newblock The {Lean} mathematical library.
\newblock In Jasmin Blanchette and C{\u{a}}t{\u{a}}lin Hri{\c{t}}cu, editors, {\em Proceedings of the 9th {ACM} {SIGPLAN} International Conference on Certified Programs and Proofs ({CPP} '20)}, pages 367--381, New York, NY, 2020. ACM.
\newblock \url{https://doi.org/10.1145/3372885.3373824}.

\bibitem{Tsallis1988}
Constantino Tsallis.
\newblock Possible generalization of {Boltzmann}--{Gibbs} statistics.
\newblock {\em Journal of Statistical Physics}, 52(1--2):479--487, 1988.
\newblock \url{https://doi.org/10.1007/BF01016429}.

\bibitem{Yu2023}
Lei Yu.
\newblock On the {$\Phi$}-stability and related conjectures.
\newblock {\em Probability Theory and Related Fields}, 186(3--4):1045--1080, 2023.
\newblock \url{https://doi.org/10.1007/s00440-023-01209-5}.

\bibitem{YuLocal}
Lei Yu.
\newblock Local optimality of dictator functions with applications to {Courtade--Kumar} and {Li--M{\'e}dard} conjectures, 2026.
\newblock Extended version, \href{https://arxiv.org/abs/2410.10147v5}{arXiv:2410.10147v5} [math.PR].

\end{thebibliography}
\end{document}